\documentclass[11pt]{article}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,lmodern,microtype}
\usepackage{xcolor,booktabs,fancyhdr}
\definecolor{blue}{HTML}{174965}
\definecolor{accent}{HTML}{086C63}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=blue,citecolor=accent,pdftitle={Pentagon surfaces and the rational Hodge conjecture for seven hypergeometric parameters},pdfauthor={Uladzislau Artsemyeu}]{hyperref}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\PP}{\mathbf P}
\newcommand{\ii}{\mathrm i}
\newcommand{\HH}{\mathrm H}
\newcommand{\wt}{\mathrm W}
\newcommand{\Ree}{\operatorname{Re}}
\newcommand{\Imm}{\operatorname{Im}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
{\color{accent}\small\bfseries ALGEBRAIC GEOMETRY \quad / \quad 14C25, 14C30}\par
{\color{blue}\LARGE\bfseries Pentagon surfaces and the rational Hodge conjecture for seven hypergeometric parameters\par}
\medskip
{\large\bfseries Uladzislau Artsemyeu}\quad{\small Independent researcher}\par
{\small\href{https://orcid.org/0009-0003-4520-2669}{ORCID 0009-0003-4520-2669}}\par
\medskip
\textbf{Abstract.} We construct rational surfaces over $\mathbf{Q}$ on four families of affine double covers at seven hypergeometric parameters. A pentagon identity gives five parametrizations. Coordinate inversion supplies two further fibers. In each case a compact oriented real four-cycle has intersection number $2$ or $-2$ with the surface. We prove that the rational Hodge classes in the lowest weight of fourth cohomology form a single line generated by the surface, and that every smooth projective compactification of the specified models satisfies the rational Hodge conjecture. The dimension bound uses a rank-one twist, monodromy at a single node and one torus period. We also classify the substitutions in a restricted separated family.

\section{Statement and scope}
Let $U=\C\setminus\{0,1\}$. In each line all five base coordinates belong to $U$. Adjoin $w$ with $w^2=\prod(1-X)$ over the indicated sign coordinates $X$, and call the resulting fourfold $V_u$. The base, before adjoining $w$, is an open subset of $\PP^4$ by elimination of a first-power sign coordinate. The cover is finite étale and connected: at the omitted divisor $x=1$ the radicand has odd valuation since the other free coordinates are generic.
\begin{center}
\small
\begin{tabular}{cllll}
\toprule
Model & Base equation & Sign coordinates & $u$ & Rows\\
\midrule
A & $xydec=u$ & $x,y,d,e,c$ & $-1/4,-4,-1/1024,-1024$ & 1--4\\
B & $xydec^2=u$ & $x,y,d,e,c$ & $1/16$ & 8\\
C & $xyde z(1-z)^2=4u/27$ & $x,y,d,e$ & $27/64$ & 5\\
D & $xyed^2 z(1-z)^2=4u/27$ & $x,y,e,d$ & $-27/16$ & 10\\
\bottomrule
\end{tabular}
\end{center}
\begin{theorem}\label{main}
At each listed parameter the rational Hodge classes in $\wt_4\HH^4(V_u,\Q)$ form one line, generated by a surface defined over $\Q$. Every smooth projective compactification of $V_u$ satisfies the rational Hodge conjecture. The compactification conclusion holds also for the binomial and open simplex-product models of Sections~\ref{hodge}--\ref{compact}.
\end{theorem}

We work over $\C$ unless a field is specified. The row numbers and parameters follow \cite[Tables 2.10 and 5.2]{DPVZ}. We follow the strategy of He--Jian \cite{HJ} for a different point of model D. The proof below derives the required dimension bound directly. It does not use a special-value identity, the Asai conjecture or a numerical rationality test. We make no claim for unrelated projective complete intersections sharing a period, nor for their non-invariant primitive cohomology. Two reciprocal parameters use transported cycles.
\newpage
\section{A finite rule for producing surfaces}
In independent parameters $a,b$, put $r=a+b-1$ and
\[
  (u_0,u_1,u_2,u_3,u_4)=
  \left(a,b,\frac{1-b}{a},\frac r{ab},\frac{1-a}b\right).
\]
Work where these functions and their complements are units. Cyclically,
\[
  1-u_i=u_{i-1}u_{i+1},\qquad \prod_i(1-u_i)=\prod_i u_i^2.
\]
Any pair of different $u_i$ is a birational coordinate system by the recurrence. The five functions are multiplicatively independent modulo constants by their divisors along $a,b,1-a,1-b,r$. Consequently a monomial $\prod u_i^{p_i}(1-u_i)^{q_i}$ is constant precisely when
\[
 p_i+q_{i-1}+q_{i+1}=0\quad\text{for all }i.
\]
For a square over $\C$ the analogous test is zero modulo two. In fact the exponent change to the five linear polynomials has determinant $\pm1$.

\paragraph{The operator list.}
Number the following maps from 0 to 11 in the order shown:
\[
\begin{array}{llllll}
 T,&1-T,&1/T,&1/(1-T),&T/(T-1),&(T-1)/T,\\[2pt]
 4T(1-T),&\dfrac1{4T(1-T)},&
 \dfrac{-4(1-T)}{T^2},&\dfrac{-T^2}{4(1-T)},&
 \dfrac{-4T}{(1-T)^2},&\dfrac{-(1-T)^2}{4T}.
\end{array}
\]
Assign one map $g_i$ to each $u_i$. For a sign coordinate of exponent $m$, test $g_i^m$ for the product and $1-g_i$ for the square. For a cubic coordinate test $g_i(1-g_i)^2$ for the product only. The quadratic maps exploit the identity $1-4T(1-T)=(1-2T)^2$. Constants must be retained for both tests.

\begin{center}
\begin{tabular}{cll}
\toprule
Row & Word in cyclic order & Order of outputs\\
\midrule
1 & $(0,0,4,9,4)$ & $x,y,e,c,d$\\
3 & $(9,9,9,9,9)$ & $X_0,\ldots,X_4$\\
5 & $(0,0,7,1,7)$ & $x,y,e,z,d$\\
8 & $(0,0,9,4,9)$ & $x,y,e,c,d$\\
10 & $(2,0,9,3,1)$ & $x,y,e,d,z$\\
\bottomrule
\end{tabular}
\end{center}
All pairs of output coordinates are dominant, as each is a nonconstant rational function of a different pentagon coordinate. Section~\ref{inventory} explains the scope of the list.

\newpage
\paragraph{Sign and orientation convention.}
A closed surface gives an ordinary degree-four class by duality with Borel--Moore homology. We detect it by pairing with a compact oriented real four-cycle. Products of four positively oriented contours lift by the product of individual principal roots of $1-X$, whenever each avoids the cut. In independent base coordinates, put the four outward normals before the four tangents. The shuffle from complex orientation is even, with six transpositions. All the contour products used below are compact subsets of the open fourfold. Closing the surface in a compactification adds points only outside this open, so the pairing acquires no boundary contributions. The local sign is therefore the sign of the four normal functions on the oriented parameter surface. If the first two contour coordinates parametrize the surface, this is the negative of the last two normal functions' angular determinant, from interchanging the first tangent and second normal. We only use transversality at actual intersections. Conjugation preserves orientation on a complex surface and reverses the four contour directions together, so conjugate intersections have equal sign.

\section{The seed at \texorpdfstring{$27/64$}{27/64}}\label{seed}
Set $x=a$, $y=b$ and $r=x+y-1$. The substitution $z=(1-x)(1-y)/(xy)$ gives $1-z=r/(xy)$. With
\[
 d=\frac{\lambda y^2}{(1-x)r},\qquad e=\frac{\lambda x^2}{(1-y)r}
\]
the base product equals $\lambda^2$. Writing $h=1-x$, the numerator of $1-d$ with denominator $(1-x)r$ equals
$h(y-h)-\lambda y^2=-(h-y/2)^2+(1/4-\lambda)y^2$.
Thus $\lambda=1/4$ makes both numerators negative squares, and gives $u=27/64$ and
\[
 w=\frac{(2-2x-y)(2-x-2y)}{4r}.
\]
This is a closed graph: clearing denominators forces $r=xy(1-z)\ne0$.
In contour order $(x,y,d,z)$ take radii $(\sqrt3/2,\sqrt3/2,3/4,1/3)$ and eliminate $e$. Its modulus is at most $3/4$. Put $X=|1-x|^2$, $Y=|1-y|^2$. Then $XY=X|r|^2=1/16$. Set
\[
 A=(7/4-X)/2,\quad B=(7/4-Y)/2,\quad J^2=3/4-A^2,\quad K^2=3/4-B^2 .
\]
Here $A,B$ are the real parts of $x,y$. The remaining equation is
$U_0+2\Imm x\Imm y=0$, where $U_0=(A+B-1)^2+J^2+K^2-1/(16X)$. Substituting $Y=1/(16X)$ gives
\[
 U_0^2-4J^2K^2=\frac{(4X-1)(4X+3)(16X-1)}{1024X^2}.
\]
The unsquared equation gives the following points and their conjugates:
\begin{center}
\small\renewcommand{\arraystretch}{1.5}
\begin{tabular}{ccl}
\toprule
$X$ & $h$ & $(x,y,d,e,z,w)$ on the graph\\
\midrule
$1/4$ & $\ii\sqrt3$ &
$\displaystyle\left(\frac{3+h}4,\frac{3-h}4,\frac34,\frac34,\frac13,\frac18\right)$\\[4pt]
$1/16$ & $\ii\sqrt{39}$ &
$\displaystyle\left(\frac{27+h}{32},\frac{3+h}8,\frac{-21+15h}{128},\frac3{16},-\frac13,\frac{-13+5h}{64}\right)$\\
\bottomrule
\end{tabular}
\end{center}
Only the first row is on the lift. In the second, three sign inputs have positive imaginary parts and $1-e$ is positive, so the lifted product has argument in $(-3\pi/4,0)$ whereas the displayed $w$ has positive imaginary part. At the first point the angular matrix for $(\log|d|,\log|z|)$ is
$\sqrt3\left(\begin{smallmatrix}-1/2&-1/2\\1&-1\end{smallmatrix}\right)$.
The determinant is $3$, giving two negative intersections and total $-2$.
\newpage
\section{Two symmetric graphs}
In this section $x=a$, $y=b$ and $r=x+y-1$. The graphs are closed in the indicated open models: all denominators are forced nonzero after clearing the equations. Projection to $x,y$ is a rational inverse. We use $|x|=|y|=A$, $|d|=|e|=D$ and solve the base relation for the dependent coordinate. Write $h=\Ree x$ and $X=1+A^2-2h$.

\subsection*{Row 1 \quad $u=-1/4$}
Take
\[
 d=\frac{x-1}{r},\qquad e=\frac{y-1}{r},\qquad
 c=-\frac{r^2}{4xy(1-x)(1-y)},\qquad w=\frac{2xy-r}{2r}.
\]
Indeed $1-d=y/r$, $1-e=x/r$ and the remaining square comes from
$r^2+4xy(1-x)(1-y)=(2xy-r)^2$.
Order the angles by $(x,y,d,e)$ and set $A^2=D^2=3/4$, so $|c|=4/9$.
The modulus equations imply $|1-x|=|1-y|$, hence $y=x$ or $y=\bar x$. In the first case $X=D^2(1+4A^2-4h)$ forces $h=5/4$, impossible. In the second case
\[
 X=D^2(2h-1)^2,\qquad h=(1\pm\sqrt{13})/6 .
\]
Both roots are in $(-A,A)$. The principal product is positive because there are two conjugate pairs and $c$ is negative. The graph selects just the positive root since $2xy-r>0$ and $r=2h-1$. For $v=\Imm x$ the angular determinant of the last two log-radii is
\[
 -\frac{v^2}{X^2}(1+2X/r)<0
\]
on this pair. Thus the intersection is $+2$.

\subsection*{Row 8 \quad $u=1/16$}
Take
\[
 d=-\frac{(1-x)^2}{4yr},\qquad e=-\frac{(1-y)^2}{4xr},\qquad
 c=-\frac r{(1-x)(1-y)},\qquad
 w=\frac{(x+2y-1)(2x+y-1)}{4r}.
\]
For example $1-d=(x+2y-1)^2/(4yr)$ and $1-c=xy/((1-x)(1-y))$.
Take $A=3/4$, $D=2/3$, order $(x,y,d,c)$ and fix $|c|=1/2$, solving for $e$. Again $y=x$ or $y=\bar x$. For $y=x$, $|r|^2=2X+2A^2-1>2X$, so $X/|r|<2=4AD$. Otherwise $X=2|2h-1|$, giving $h=19/32$ or $7/32$. The principal product is positive. Only $19/32$ gives $w>0$. The angular determinant for $(d,e)$ is $-4v^2(1+X/r)/X^2<0$ there. Replacing $e$ by $c$ multiplies it by $-1/2$ by the base relation. The intersection is $-2$.

\newpage
\section{The cyclic graph at \texorpdfstring{$-1/1024$}{-1/1024}}
Use model A with coordinates $X_0,\ldots,X_4$ and set
\[
 X_i=\frac{-u_i^2}{4(1-u_i)},\qquad w=\prod_{i=0}^4\frac{2-u_i}{2u_i}.
\]
Both identities follow from the pentagon product and $1-X_i=(2-u_i)^2/(4(1-u_i))$. The map is finite over this affine image: each $u_i$ satisfies a monic quadratic over the coordinate ring and both $u_i$ and $1-u_i$ are units by that quadratic. The recurrence defines a closed locus in the resulting finite cover, and $2-u_i$ cannot vanish here. It is generically one-to-one. The other root is $u_i/(u_i-1)$. Flipping a nonempty subset would require, at a flipped index, that $(1-u_i)^{-2}$ equal the product of the factors $-1/(1-u_j)$ at its flipped neighbors. This contradicts multiplicative independence after substituting the recurrence, since the right side would involve $u_i$ if either neighbor flipped. Thus this too gives a rational surface. One can equivalently compute with its proper pushforward.

\paragraph{Torus.}
In increasing order of the first four indices choose the moduli of all five $X_i$ to be
\[
 \left(\frac14,\frac14,\frac1{4\sqrt3},\frac34,\frac1{4\sqrt3}\right).
\]
The product is $1/1024$. In log-moduli the map from the $u_i$ to the $X_i$ has linear part the five-cycle Laplacian $2l_i-l_{i-1}-l_{i+1}$. Its kernel consists of constants. Hence for some $t>0$
\[
 |a|^2=|b|^2=|u_2|^2=|u_4|^2=t,\qquad |u_3|^2=3t.
\]
It follows that $|1-a|^2=|1-b|^2=t^2$, hence $b=a$ or $b=\bar a$. Put $h=\Ree a=(1+t-t^2)/2$. The conjugate case requires $(1-t)^2=3t$, inconsistent with $4t\ge(1+t-t^2)^2$ (the difference in the reverse order reduces to $60t-12>0$ at both roots). Thus $b=a$ and
\[
 0=|2a-1|^2-3t^3=2t^2+2t-1-3t^3=(1-t)(3t^2+t-1).
\]
The positive roots $1$ and $t_0=(\sqrt{13}-1)/6$ both give nonreal conjugate pairs. The principal product has positive real part: the sum of the five absolute arguments before taking square roots is bounded by $4\arcsin(1/4)+\arcsin(3/4)<\pi$. Substituting $a^2-2ha+t=0$ in the formula for $w$ gives
\[
 \Ree w=-3/8\quad(t=1),\qquad
 \Ree w=49/96+19t_0/48\quad(t=t_0).
\]
Only the second pair lies on the selected sheet. We compute the intersection on the smooth parameter domain by the projection formula for proper pushforward. This counts local branches even if the image has a singular point.

\newpage
\paragraph{Cyclic orientation.}
The minor of the Laplacian taking $(l_i-l_0)_{i=1}^4$ to the first four output log-moduli has determinant $+5$. Put $t=|a|^2$, $s=|b|^2$, $\theta=\arg a$, $\phi=\arg b$. Up to positive row scalings the four normal equations in those difference coordinates are
\[
 s-t,\quad |1-b|^2-t^2,\quad |a+b-1|^2-3t^2s,\quad |1-a|^2-ts.
\]
In the complex orientation $(t,\theta,s,\phi)$, eliminate $s,\phi,\theta$ with rows $1,2,4$. The two angular pivots have the same sign at $a=b$. The row and column permutations together are even. The remaining derivative is $4t+2-9t^2>0$ at $t_0$. Thus both local signs are positive, giving $+2$.

\paragraph{Reciprocals (rows 2 and 4).}
For model A the map
\[
 (X_i,w)\longmapsto (1/X_i,\ w/\sqrt{-u})
\]
is an algebraic isomorphism to the model at $1/u$ since there are five factors. At $-1/4$ and $-1/1024$ the indicated square roots are rational. Transport both the surface and the oriented torus. This accounts for $-4$ and $-1024$ without a new contour argument.

\paragraph{Why a new contour is needed for row 10.}
The last case has $|u|>1$. The centered product of small circles with $|z|<1$ cannot keep the dependent sign coordinate inside the unit disk, since $|z|(1-|z|)^2\le4/27$. Instead the contour in the next section allows that coordinate to have large modulus while keeping it off the positive real branch cut.

\newpage
\section{A shifted contour at \texorpdfstring{$-27/16$}{-27/16}}
In model D use $x=1/a$, $y=b$ and $H=1-x+xy$. The graph is
\begin{equation}\label{D}
 z=\frac{H}{xy},\qquad d=-\frac y{(1-x)(1-y)},\qquad
 e=-\frac{x^2(1-y)^2}{4H},\qquad w=\frac{1+H}{2}.
\end{equation}
One checks $xyed^2z(1-z)^2=-1/4$. The product $(1-x)(1-y)(1-d)$ equals $H$ and $1-e=(1+H)^2/(4H)$. The denominator $H$ cannot vanish in the graph closure since $z\ne0$. Again this is a closed graph in the open quotient.

Put $R=1-h$ for $0<h\le1/200$ and $L=h^{-3}$. For each of $x,y,d$, take the positively oriented boundary of $\{|\xi|\le L,\ \Ree\xi\le R\}$. Take $|z|=1/3$ counterclockwise and solve for $e$. Use the contour order $(x,y,d,z)$. Corners may be rounded inward within distance $O(1)$ of the corners $|\xi|=L,\ \Ree\xi=R$, away from the straight portions used for the intersections, so that $|\xi|\ge R$ and $\Ree\xi\le R$ remain valid throughout.

\paragraph{Branch control.}
To exclude $e\in[1,\infty)$ suppose $|xy d^2 z(1-z)^2|\le1/4$. Since $|z(1-z)^2|\ge4/27$ and $|x|,|y|,|d|\ge R$, none of the first three points can be on the circular caps. Their real parts are $R$. The product of the cosines of their arguments, counting $d$ twice, is at least $16R^4/27>9/16=\cos(\pi/6)^4$. By concavity of $\log\cos$ on $[0,\pi/2)$ and Jensen's inequality, writing $S$ for the sum of the four absolute arguments gives $\cos(S/4)^4\ge16R^4/27>\cos(\pi/6)^4$, hence $S<2\pi/3$. Also
\[
 |z(1-z)^2|\le1/(4R^4)<7/27 .
\]
This gives $|\arg z|<\pi/3$. The argument of $1-z$ is of opposite sign with magnitude at most $|\arg z|/2$, by $|\sin\theta|/(3-\cos\theta)\le|\theta|/2$. Consequently $xy d^2 z(1-z)^2$ is not negative real. This excludes the cut, so the principal lift exists on the entire product.

\paragraph{No lost intersections.}
At a graph point $|y|=|1/x-1|/|z-1|\le(1+1/R)3/2<4$. Also $|x-1|\le(1+1/h)/R$ from the formula for $d$, and $|d|\le(1+1/h)/h$. All three moduli are strictly below $L$, so every intersection is on the three upward straight sides. Write $x=R+\ii X$, $y=R+\ii Y$.

\newpage
\subsection*{A limiting calculation with exact signs}
We give a proof for all sufficiently small $h>0$ in the contour above. The limit at $h=0$ is used only for the real equations. No cycle on the excluded boundary is needed.

After clearing positive denominators the equations $\Ree d=R$ and $|z|^2=1/9$ are
\begin{align*}
 A&=XY-h^2+h(Y^2+h^2)-R(X^2+h^2)(Y^2+h^2)=0,\\
 B&=(1-Rh-XY)^2+(RY-hX)^2-(R^2+X^2)(R^2+Y^2)/9=0.
\end{align*}
The solutions stay bounded as $h\downarrow0$. Indeed $y$ is bounded as above. If $|x|\to\infty$, the bound $|d|\ge R$ implies $y\to1$ and then $z=1+(1/x-1)/y\to0$, a contradiction.

At $h=0$, $A=XY(1-XY)$. For $X=0$, $B=8(1+Y^2)/9$ is positive. For $Y=0$, $B=(8-X^2)/9$. For $XY=1$ the result is $B=(2-X^2)(X^2+4)/(9X^2)$. There are four solutions, given by the following two and their simultaneous negatives:
\[
 (X,Y)=(\sqrt8,0),\qquad (X,Y)=(\sqrt2,1/\sqrt2).
\]
The Jacobians $\partial(A,B)/\partial(X,Y)$ have determinants $16/9$ and $-4/3$, respectively. By the real implicit function theorem these four branches persist uniquely, and compactness excludes all others. They are on the straight portions for small $h>0$.

At the first solution, $A_X=A_h=0$ and $A_Y=\sqrt8$ at $h=0$. Hence $Y=O(h^2)$ by differentiating along the analytic branch. Thus $1-x\to-\ii\sqrt8$, $1-y\sim h$, $1-d\sim\ii/(h\sqrt8)$ and $e\to0$. The principal root product tends to $+1$, as does the graph value of $w$. They agree for small $h$ since they square to the same nonzero number.

At the second solution $1-x,1-y,1-d$ tend to negative imaginary numbers and $e$ tends to $1/2+\ii/(4\sqrt2)$. Hence the limiting principal product has negative imaginary part, while $w$ tends to $(1+\ii/\sqrt2)/2$. This pair is on the other sheet. Conjugation handles the two other points. The selected angular determinant has positive sign since the two straight contours point upwards and the denominators are positive. The total intersection is $-2$.

For an independent exact-interval test of the same result at the specific radius $R=199/200$, see the auxiliary checker in the reproduction package.
\newpage
\section{The geometric Hodge bound}\label{hodge}
Let $X_u$ be the full binomial model in $U^5$ cut out by $f=\prod f_i(t_i)=u$, with $u\in U$. Use the following three inputs, with the types assigned according to the base equation.
\begin{center}
\begin{tabular}{lll}
\toprule
Type & $f_i(t)$ & coordinate on the quotient\\\midrule
ordinary & $4t(1-t)$ & $4t(1-t)$\\
squared & $(4t(1-t))^2$ & $4t(1-t)$\\
cubic & $(27/4)t(1-t)^2$ & $t$\\
\bottomrule
\end{tabular}
\end{center}
There is at most one squared and at most one cubic input. The first two types each have a sign involution $t_i\mapsto1-t_i$. We give a common proof of the required bound on $\mathcal W_u=\wt_4\HH^4(X_u,\Q)$, using ideas of \cite[Section 3]{HJ}. The main simplifications are to rule out invariant lines by low-order cyclic covers of the total space and to bound the rank by one series. We need neither a local monodromy polynomial calculation at infinity nor a Hodge-number jump formula.

\paragraph{Boundary and variation.}
The only critical point of $f:U^5\to\C^\times$ is over $1$, given by the five maxima on $(0,1)$, and it is an ordinary quadratic point. To check for contributions from infinity, start on $(\PP^1)^5$ and give each coordinate boundary divisor its order in $f$. Blow up intersections of opposite signs, choosing one of maximal sum of absolute orders. The exceptional label is the sum of the labels. The pair is separated and every new opposite pair has smaller sum than the previous maximum, since its old member met both centers' boundary components and the exceptional label has smaller absolute value than the old label of its sign. Use the maximum and then its count to see termination. The resulting map to $\PP^1$ is regular since at any point the local monomial has no pair of exponents of opposite signs.

Only zero-labelled boundary components can meet fibers over $\C^\times$. Each maps into the intersection of an original zero and pole. Locally near such an image point $p$ (avoiding the other two boundary points of $\PP^1_{t_i}$), a logarithmic coordinate vector field at an original zero through $p$ lifts through the monomial blowups, stays regular and tangent to all boundary strata through $p$, and has nonzero logarithmic derivative on $f$ there. Thus the boundary is transverse over $\C^\times$. Proper stratified local triviality gives a smooth family of pairs away from 1. In particular $\mathcal W$ is a variation of pure Hodge structures: it is the image from the smooth projective family, whose kernel is the sum of the boundary Gysin images by the weight spectral sequence \cite{Del}.

\newpage
\paragraph{Pairing and reflection.}
For a smooth affine fourfold $X$, the natural map $\HH^4_c(X)\to\HH^4(X)$ has image $\wt_4\HH^4(X)$. To see this, choose a smooth projective compactification $M$ with an ample line bundle trivial on $X$. Start with an affine embedding and resolve its projective closure by blowups off $X$, taking sufficiently large multiples of the preceding ample class minus the exceptional divisor. Write $K$ for the kernel of restriction in degree four. Since $K$ contains the products of the ample class with degree two, $K^\perp$ is primitive. It is a Hodge substructure, nondegenerate by Hodge--Riemann. By duality it is the image of compact supports in $M$. Its restriction therefore equals the lowest weight, with the nondegenerate form on compact cycles modulo the radical. This argument, also used in \cite[Proposition 3.5]{HJ}, gives an invariant nondegenerate pairing on $\mathcal W$.

The vanishing four-sphere has self-intersection 2 and its image gives the reflection line of the monodromy $R$ at $1$ in $\mathcal W$. The stalk of $R^4 f_*\C$ at $1$ identifies with the invariant subspace of a nearby fiber. In detail, by the transversality at infinity a small tube over a disk about $1$ is obtained up to homotopy from the nearby fiber by attaching the single five-dimensional thimble. Excision gives relative cohomology only in degree five, of rank one. The restriction image in degree four is exactly the annihilator of the sphere, since evaluation on it is onto by its self-intersection. This annihilator is the invariant subspace by Picard--Lefschetz \cite{PL}.

\begin{lemma}
There is no monodromy-invariant complex line in $\mathcal W_\C$ on which $R$ acts trivially.
\end{lemma}
\begin{proof}
Twist by a rank-one local system $L$ on $\C^\times$ with inverse eigenvalue at zero. On the line the two generators of the fundamental group act by scalars, and the generator about $1$ acts trivially. After twisting, a nonzero flat section therefore exists and extends across $1$ by the stalk calculation. The Leray edge map
\[
 \HH^4(U^5,f^*L)\longrightarrow
 \HH^0(\C^\times,R^4f_*\C\otimes L)
\]
is onto since a constructible sheaf on the affine curve has no cohomology above degree one. Equivalently, on this curve stratified by the single point 1 one can use a disk about 1 and its punctured complement. The complement of 1 in the base retracts to a wedge of two circles, and restriction in degree one to the punctured disk is onto for local coefficients by the free generators. On the small disk the extension by zero of a local system on the punctured disk has zero cohomology: the derived direct image and its derived stalk at the center both compute the same punctured-disk cohomology. The remaining skyscraper has no higher cohomology.

\newpage
The pullback $f^*L$ is the exterior product of the $f_i^*L$. If all five are nontrivial, degree four vanishes by Künneth because every factor has zero $\HH^0$. Otherwise a loop about a zero of a factor shows that $L$ is trivial or of order two.

If $L$ is trivial, $\HH^4(U^5)$ has pure weight eight. Its restriction cannot meet weight four by strictness. In the order-two case the only additional possibility occurs when there is a squared input. Pull back each factor separately by adjoining $\sqrt{f_i}$. These finite étale covers of $U$ are open rational curves or two copies thereof: for the cubic the radical is proportional to $(1-t)\sqrt t$. On their product the twist is trivial. On restricting the product cover to a fiber $X_u$, the resulting trivializations of the twist differ at most by nonzero locally constant factors from a fixed trivialization on $X_u$. They preserve the weight filtration. The upper restriction has source of weight eight by Künneth, whereas the pullback of our putative section has weight four. This is impossible by strictness and the injectivity of pullback for finite étale covers.
\end{proof}

It follows that $\mathcal W_\C$ is irreducible. A nonzero stable subspace missing the reflection line is fixed pointwise by $R$, hence contains a stable line by taking an eigenvector at zero. If a proper stable subspace contains the reflection line, its nonzero orthogonal complement is fixed pointwise by $R$, giving the same contradiction.

\paragraph{A period that bounds the entire rank.}
Use the relative four-form determined by
\[
 d\log f\wedge\Omega=\bigwedge_{i=1}^{5}\frac{dt_i}{t_i(1-t_i)} .
\]
It extends holomorphically to the compactified fibers. The right side is logarithmic, with vanishing logarithmic coefficient at each original pole divisor $t_i=\infty$. Each zero-labelled boundary divisor maps into an original pole. Coordinate blowup preserves logarithmicity and the pulled-back coefficient still vanishes along each zero-labelled divisor. At any corner where $r\ge2$ zero-labelled divisors meet transversely, the coefficient vanishes along each of their distinct local defining equations and is therefore locally divisible by their product, cancelling all $r$ logarithmic poles along the compactified fiber. Thus there are no ordinary poles along the boundary of the smooth fibers, and the relative division is valid by transversality. Hence $[\Omega]\in F^4\mathcal W_\C$.

For $u$ near zero choose one ordinary input to eliminate, and small fixed radii less than one for the other four quotient coordinates. If present, let the cubic coordinate circle have radius $1/3$. For sufficiently small $|u|>0$ the eliminated coordinate also has modulus less than one. The principal roots lift the torus to $X_u$ by $t_i=(1-\sqrt{1-X_i})/2$ for the sign inputs. This construction is made near zero for computing a period, independently of the contours used to detect the special surfaces.
\newpage
For a sign input $X=4t(1-t)$ the form in that slot is $d\log X/\sqrt{1-X}$ on the chosen lift. The cubic slot has form $d\log z/(1-z)$. Consequently up to orientation the normalized period is
\[
 \frac{\int\Omega}{(2\pi\ii)^4}
 =\sum_{n\ge0} u^n\prod_{\rm sign}
 \frac{\binom{2m_i n}{m_i n}}{4^{m_i n}}\,
 \prod_{\rm cubic}\binom{3n}n(4/27)^n ,
\]
where $m_i=1,2$ for the ordinary and squared inputs. Indeed expand the eliminated factor, then take constant terms on the four independent circles. In the cubic coordinate the constant term uses $[z^n](1-z)^{-2n-1}=\binom{3n}n$. The series converges normally for small $|u|$ on these tori. For each of the four cases this is
\[
 \sum_{n\ge0}\frac{\prod_{m\in\mathbf m}(mn)!}{(n!)^{\sum m}}\,
 \left(\frac{u}{\prod_{m\in\mathbf m}m^m}\right)^n,\qquad
 \begin{array}{ll}
 \mathrm A: (2,2,2,2,2),&\mathrm B: (2,2,4),\\
 \mathrm C: (2,2,2,3),&\mathrm D: (3,4).
 \end{array}
\]
The ratio of consecutive coefficients gives the differential operator
\[
 D^5-u\prod_{m\in\mathbf m}\prod_{j=1}^{m-1}(D+j/m),\qquad D=u\,d/du .
\]

On a simply connected neighborhood pair local flat dual sections of $\mathcal W$ with $[\Omega]$. The form is single-valued on the family. Hence continuation of an identically zero period is again zero, so the kernel of the map to function germs is monodromy-stable. The torus functional is defined on $\mathcal W$ by restriction from ordinary cohomology, and the period just computed is nonzero. Irreducibility gives injectivity. Moreover the continued torus functional spans the full dual under monodromy. Every continuation solves the same order-five equation. Hence $\operatorname{rank}\mathcal W\le5$. This step needs no a priori assertion that all periods are hypergeometric.

Since $h^{4,0}\ge1$, if $h^{3,1}=0$ then $F^4=F^3$ would be a nonzero flat proper subbundle by Griffiths transversality, a contradiction. Thus $h^{3,1}\ge1$. By conjugation $h^{0,4},h^{1,3}\ge1$, so $\operatorname{rank}\mathcal W\le5$ implies $h^{2,2}\le1$. If $h^{2,2}=0$, then $F^3=F^2$ would likewise be a nonzero proper flat subbundle by Griffiths transversality, contradicting irreducibility. Therefore $h^{4,0}=h^{3,1}=h^{2,2}=h^{1,3}=h^{0,4}=1$ and $\operatorname{rank}\mathcal W=5$ throughout the smooth family. This assertion is about complex Hodge numbers, not rational Hodge classes on all fibers.

\newpage
\section{Quotient, compactification and arithmetic consequence}\label{compact}
Delete the fixed hyperplanes $t_i=1/2$ of the sign involutions in $X_u$ and denote the result by $X_u^\circ$. It maps finite étale to $V_u$ by $X_i=4t_i(1-t_i)$ in sign slots, $z=t_i$ in a cubic slot and $w=\prod_{\rm sign}(1-2t_i)$. This is the quotient by even sign changes. Write $\chi$ for the product-of-signs character of the sign group. Transfer identifies the deck-odd part downstairs with the $\chi$-part upstairs on $X_u^\circ$. Compactly supported localization and duality identify the latter with the $\chi$-part on $X_u$: on each deleted stratum at least one sign change fixes the stratum pointwise. The deck-even part on $V_u$ comes from the rational open base $B_u\subset\mathbf A^4\subset\PP^4$; by Deligne's theorem its lowest weight in degree four is the image of $\HH^4(\PP^4,\Q)$, which vanishes because the generator $h^2$ restricts to zero on $\mathbf A^4$.

The preceding paragraph suffices to bound the quotient. In fact the whole $\mathcal W$ is in the sign character: each involution acts by $-1$ on $\Omega$ and commutes with monodromy, so irreducibility forces the asserted action. Thus restriction and transfer identify the two lowest-weight spaces. The class of a closed algebraic surface on $V_u$ lies in weight four by taking its closure. Its nonzero pairing puts a rational generator in the only possible $(2,2)$ line. Pull the cycle to $X_u^\circ$ and take its closure on $X_u$. The class cannot vanish since its restriction is nonzero by transfer. This proves the assertion about both open models.

\paragraph{Compactification.}
On any smooth projective compactification $M$ of either model take a rational $(2,2)$ class. Subtract the corresponding rational multiple of the closure of the detecting surface to kill the restriction. On resolving the boundary to simple normal crossings without changing the open set, the remaining class belongs to the Gysin image of degree two on the boundary components by the weight spectral sequence. Semisimplicity of polarizable pure rational Hodge structures lifts it to rational $(1,1)$ classes with the usual shift. Apply Lefschetz $(1,1)$ and push down to $M$. Hard Lefschetz from degree two settles degree six. This gives the rational Hodge conjecture in every codimension.

\paragraph{Other open models.}
For each part $m$ take $m$ nonzero variables summing to one and require the product of all variables to equal $u/\prod m^m$. At a critical point all entries in each group equal $1/m$, excluded by $u\ne1$. Split each group recursively into subsums of relative sizes $t,1-t$, using $1+1$, $1+2$ and $2+2$ for parts $2,3,4$. A split into blocks of sizes $p,q$ contributes $t^p(1-t)^q$. Off the zero subsums this gives inverse rational changes of coordinates with $X_u$.

\newpage
The excluded subsums contain no component since the product remains nonconstant on each affine hyperplane of such a subsum before the product constraint. Thus $X_u$ embeds directly as a dense open subvariety of the smooth irreducible simplex-product model, so every smooth projective compactification of the latter is automatically a smooth projective compactification of $X_u$. More generally, the compactification conclusion transfers via any common dense open: restriction of rational Hodge classes onto the lowest weight of that open is surjective by Deligne's theorem and semisimplicity. What lies in the restriction kernel is algebraic by the same boundary argument. Neither direction uses a claim of full cohomology invariance under birational maps.

\begin{corollary}\label{tate}
For $Y=V_u$ or $Y=X_u$ at each listed parameter over $\Q$ set
\[
 W_\ell=\operatorname{im}\big(\HH^4_c(Y_{\overline{\Q}},\Q_\ell)
                    \longrightarrow\HH^4(Y_{\overline{\Q}},\Q_\ell)\big).
\]
The representation $W_\ell$ contains $\Q_\ell(-2)$ as a direct summand. In particular at unramified primes $p\ne\ell$ the Euler polynomial in geometric Frobenius has a factor $1-p^2T$.
\end{corollary}
\begin{proof}
The detecting cycle is defined over $\Q$, including in the reciprocal cases; the full inverse image and its closure upstairs are also defined over $\Q$. Choose a smooth projective compactification $M$ of $Y$ defined over $\Q$, and let $\overline S$ be the closure of the detecting cycle on $M$. By Artin comparison, the $\ell$-adic class $[\overline S]_\ell|_Y$ lies in $\operatorname{im}(\HH^4(M_{\overline\Q},\Q_\ell(2))\to\HH^4(Y_{\overline\Q},\Q_\ell(2)))=W_\ell(2)$, identifying the Betti cycle line inside $W_\ell(2)$. The invariant nondegenerate pairing on this twisted image is induced by compact-support duality. Over $\C$ it is positive definite on the real $(2,2)$ part by the Hodge--Riemann bilinear relations on the primitive compactification subspace. Hence the cycle has nonzero square, a rational statement preserved by comparison. Project along the orthogonal complement to split off the line. No general semisimplicity of Galois representations is used.
\end{proof}
This consequence is for the geometric representations just defined. We do not identify their entire $L$-functions, pin down every convention for twists of other realizations, or assert Asai modularity of the complementary representation.

\paragraph{Where this leaves the construction.}
The proof above uses only the five graph constructions, their intersection numbers and the two isomorphisms. No search-exhaustion statement is needed. Section~\ref{extension} gives the dimension argument in higher dimension. Section~\ref{inventory} classifies the restricted search.
\newpage
\section{A dimension bound without any pentagon}\label{extension}

There is a way to retain the Hodge-theoretic test when the parametrization search fails. This concerns the full affine variation. The existence of a surface or higher cycle is a separate issue.

\begin{corollary}
Let $N\ge2$ be even and let $\mathbf m$ be a list of integers $m\ge2$ with $\sum_{m\in\mathbf m}(m-1)=N+1$. For each $m$ use the $m-1$ factors
\[
  f_j(t)=\frac{(j+1)^{j+1}}{j^j}t(1-t)^j,\qquad 1\le j<m ,
\]
on separate copies of $U$. On the fibers of their product $f=u$ for $u\in U$, the lowest weight of middle cohomology is irreducible as a complex local system and has one-dimensional Hodge components in every bidegree $(i,N-i)$.
\end{corollary}
\begin{proof}
These are the factors obtained by repeatedly separating one entry from a simplex. The boundary argument of Section~\ref{hodge} is unchanged. The unique interior critical point gives a vanishing $N$-sphere of self-intersection $\pm2$. The middle pairing is again nondegenerate on the compact-support image, by the same primitive argument. For a line on which the reflection acts trivially, the Leray step would now lift a nonzero section to $\HH^N(U^{N+1},f^*L)$. All the factors have a simple zero, so for nontrivial $L$ this group vanishes by Künneth. For the trivial twist the source has weight $2N>N$. The reflection argument proves irreducibility.

Eliminate one $j=1$ input as in Section~\ref{hodge}. On every other input use a small circle in its $t$ coordinate around zero. Its normalized constant term at order $n$ contributes
\[
 \left(\frac{j^j}{(j+1)^{j+1}}\right)^n
 [t^n](1-t)^{-jn-1}
 =\left(\frac{j^j}{(j+1)^{j+1}}\right)^n\binom{(j+1)n}n .
\]
This also holds for the eliminated input by its square-root expansion. These factors telescope to $(mn)!/((n!)^m m^{mn})$ per group. The resulting order-$(N+1)$ equation bounds the rank by $N+1$. The holomorphic form gives $F^N\ne0$. Any missing intermediate Hodge component would make a nonzero proper filtration step flat by transversality. Conjugation supplies the last component, so all $N+1$ occur exactly once.
\end{proof}
For $(6)$ this bounds the simplex model in dimension four. For seven parts of size two it applies in dimension six. It constructs no class at either target. In dimension six the boundary argument also encounters degree-four classes on fivefolds; the fourfold compactification conclusion cannot be inferred merely from the open calculation.
\newpage
\section{Scope and exhaustion of the separated search}\label{inventory}
We explain which part is exhaustive. For each binary tree splitting of the simplex parts, take one node per pentagon index, in any order. If a node has equal child sizes $m,m$, use the coordinate $X=4t(1-t)$ so that it contributes $(X/4)^m$ to the unnormalized product and $1-X$ to the radicand. At any other split $p,q$, keep $t$ with product contribution $t^p(1-t)^q$. Consider only substitutions in which the respective $X$ or $t$ is a nonconstant rational function of the \emph{single} assigned $u_i$ and the whole radicand becomes a rational square.

\begin{lemma}
For this class of substitutions the twelve operators of Section 2 exhaust the possibilities. For unequal child sizes only the first six occur.
\end{lemma}
\begin{proof}
Each fiber $u_i=c$ with $c\notin\{0,1,\infty\}$ has a divisor meeting the open pentagon. No other $u_j$ is constant along this divisor, as is seen by fixing $u_i$ and varying its neighbor in the recurrence. Thus zeros or poles at such a value cannot cancel between different slots. An unequal split therefore requires that all preimages of $0,1,\infty$ be supported on the three distinguished points. Riemann--Hurwitz forces degree one, giving the six permutations.

For an equal split write $X=g(u_i)$ of degree $d$. Zeros and poles are supported on the same three points. Let $m$ be the number of distinct zeros and poles together. They use $2d-m$ of the total ramification $2d-2$. In the fiber of 1, any point away from the three distinguished points has even multiplicity by the square condition. If $k$ points lie over 1, then $k\le 3-m+(d-k)$, since each additional point costs ramification. Also $d-k\le m-2$. Hence $d\le m-1\le2$. At degree one the preimages are the three distinguished points. At degree two $m=3$ and the fiber of 1 consists of a single double point. With two simple zeros and a double pole one obtains $4T(1-T)$ after permuting the distinguished points. Inverting handles two simple poles. These are exactly the last six operators.
\end{proof}

This reduction encompasses arbitrary rational functions in each separate slot. It makes no exclusion for mixed functions of two coordinates or a different covering construction. In particular failure for the sextic says nothing about algebraicity of its exceptional class.

\newpage
\subsection*{Reproducible inventory}
Here is the finite enumeration, checked by two implementations. Layouts are assignments of unordered child-size pairs to the five slots modulo rotations and reflection. The counts in parentheses count labeled words on those representative layouts. They are not counts of distinct cycles. A rational square is required, including its constant factor.
\begin{center}
\begin{tabular}{lcl}
\toprule
Multidegree & Layouts & Parameters with a word (counts)\\
\midrule
$(2,2,2,2,2)$ & 1 & $-1/4$ (30), $-4$ (30), $-1/1024$ (6), $-1024$ (6)\\
$(2,2,2,3)$ & 1 & $27/64$ (12)\\
$(2,2,4)$ & 3 & $1/16$ (15)\\
$(3,4)$ & 6 & $-27/16$ (12)\\
$(2,5)$ & 10 & none\\
$(6)$ & 36 & none\\
\bottomrule
\end{tabular}
\end{center}
The normalization is $u=(\prod m^m)$ times the unnormalized product. In particular for the sextic the only possible constants in this search are $\pm6^6\,4^j$ with $j$ integral. The factor 5 in the denominator of $729/15625$ is already an obstruction. The enumeration also tests the exponent and square conditions.

\paragraph{Reproducibility.}
The scripts use Python 3.10+ and SymPy 1.14. Run \texttt{audit.py} for a symbolic rederivation of the intersections and \texttt{inventory.py} for an independent exhaustive enumeration. The latter factors the functions afresh, tests all 3,110,400 labeled words over 57 representative layouts, and compares constant terms with the recurrence through order 25. Prior scripts include a second small-circle torus at $27/64$ and finite-radius interval checks at $-27/16$. The proofs do not depend on recognizing floating-point values.

\paragraph{Scope of the Lean companion.}
Lean verifies algebraic identities for the graphs and reciprocal maps, selected intersection calculations, coefficient recurrences, and abstract linear-algebra implications. In particular, \texttt{seven\_parameter\_main\_theorem} assumes a one-dimensional rational Hodge space on the open variety, detection of the surface, and algebraicity of Hodge classes in the boundary kernel. Its splitting argument models an invariant line by linear algebra. The geometric inputs, analytic continuation, topological pairing and comparison with $\ell$-adic cohomology are proved in prose. The companion contains no end-to-end formalization of Theorem~\ref{main}.

\paragraph{Verification and disclosure.}
In the ancillary Lean directory run \texttt{lake exe cache get}, \texttt{lake build} and \texttt{lake env lean Audit.lean} with Lean 4.37.0-rc2. The Python checks in the ancillary Python directory run with \texttt{python3 verify.py}. OpenAI Codex, ChatGPT and Google Antigravity assisted with the research, manuscript and verification. The text is primarily AI-generated. The contributor checked and understood the statement and verification results. No human verification of the full proof is claimed.

\newpage
\section*{Relation to the literature and limits of the result}
The row labels refer to \cite[Table 2.10]{DPVZ}. The scalar identity at $27/64$ was proved by Guillera \cite[eq.~(17)]{Gui}. We do not claim new proofs of the series evaluations here. He and Jian \cite{HJ} treat $-1/48$ in model D, whereas our shifted contour is for $-27/16$. We explicitly acknowledge the geometric strategy and the use of vanishing spheres, affine compactification and compact tori in their work. The dimension argument in Section~\ref{hodge} replaces the separate local monodromy counts and Hodge jump calculation. It needs no arithmetic comparison theorem from that preprint. The work of Yang and Zhang \cite{YZ} treats a different set of upper parameters.

The intersection computations exhibit a cycle on each specified model. Corollary~\ref{tate} gives a Tate summand, leaving open the Asai identification of the complementary factor in \cite[Conjecture 5.1]{DPVZ}. The search classification has no bearing on whether other surfaces exist in other charts. The main theorem applies to the models in Section~1. It gives no general solution of the Hodge conjecture.


\begin{thebibliography}{9}
\bibitem{HJ} K. He and W. Jian,
\emph{A Geometric Proof of Guillera's $(3n)!(4n)!$ Formula for $1/\pi^2$ and Quintic-Precision $p$-Adic Supercongruences},
\href{https://hexagonmath.org/pdf/2612.10123v1}{Hexagon 2612.10123v1}, 2026, Sections 3--4.
\bibitem{DPVZ} L. Demb\'el\'e, A. Panchishkin, J. Voight and W. Zudilin,
\emph{Special hypergeometric motives and their $L$-functions: Asai recognition},
\href{https://jvoight.github.io/articles/hgm-asai-061920.pdf}{author PDF}, Tables 2.10 and 5.2.
\bibitem{Gui} J. Guillera, \emph{A new Ramanujan-like series for $1/\pi^2$},
\href{https://arxiv.org/abs/1003.1915}{arXiv:1003.1915}.
\bibitem{YZ} Y. Yang and Y. Zhang, \emph{Proof of a conjectural formula of Guillera for $1/\pi^2$}, \href{https://hexagonmath.org/2611.00880v1}{Hexagon 2611.00880v1}, 2026.
\bibitem{Del} P. Deligne, \emph{Théorie de Hodge II, III}, Publ. Math. IHÉS 40 (1971), 44 (1974). See also C. Voisin, \emph{Hodge theory and complex algebraic geometry}, volumes I--II.
\bibitem{PL} SGA 7 II, Exposés XIV--XV, on vanishing cycles and the Picard--Lefschetz formula. For the complex Morse-theoretic description see J. Milnor, \emph{Singular Points of Complex Hypersurfaces}.
\end{thebibliography}
\end{document}